\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,xcolor,xurl,tikz}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,hypertexnames=false]{hyperref}
\hypersetup{pdfstartview=FitH,pdfcreator={},pdfproducer={}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\code}[1]{\mbox{\texttt{#1}}}
\allowdisplaybreaks[2]
\newtheorem*{escape}{Null escape}
\title[The Einstein--Rosen equations and the motion of wormholes]{The Einstein--Rosen Equations Fail to Determine\\ the Motion of Wormholes}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\qquad\doi{10.5281/zenodo.25758279}}
\ifdefined\pdfobj
\def\proofzip{The_Einstein-Rosen_Equations_Fail_to_Determine_the_Motion_of_Wormholes.zip}
\IfFileExists{\proofzip}{%
\immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\proofzip} >>} file {\proofzip}%
\edef\proofstream{\the\pdflastobj}%
\immediate\pdfobj{<< /Type /Filespec /F (\proofzip) /UF (\proofzip) /EF << /F \proofstream\space 0 R >> >>}%
\edef\proofspec{\the\pdflastobj}%
\pdfnames{ /EmbeddedFiles << /Names [(\proofzip) \proofspec\space 0 R] >> }%
}{}%
\fi
\begin{document}
\begin{abstract}
Two solutions can have identical pasts and identical late futures, yet their wormholes move differently in between. In 1935 Einstein and Rosen argued that excluding singularities would let their field equations determine the motion of particles represented by bridges. We disprove this implication for their polynomial vacuum equation alone. We construct a continuum of smooth solutions with two spherical throats of fixed radius. The metrics agree outside a finite time interval. A Lorentz-invariant diameter distinguishes their motions even under chains of proper degree-one pullbacks through doubles. The determinant vanishes quadratically at each throat. The solutions are inextendible among metrics with timelike folds. Their diffeomorphism orbits are closed relative to inextendible doubles with two such folds. The sheets are flat and the kernel is radial. From every regular point light can escape to infinity without crossing either throat. The result leaves ordinary black-hole evolution and vacuum Cauchy uniqueness intact.
\end{abstract}
\maketitle
\section{What must a bridge determine?}
Einstein and Rosen proposed that a spatially finite surface joining two sheets could represent a particle. For several bridges they wrote that the equations \textquotedblleft determine both the field and the motion of the particles\textquotedblright{} \cite[p.~73]{ER}. Their next sentence left the many-particle problem open. Einstein returned to the argument from regularity in 1936 \cite[pp.~378--380]{E}. They gave no modern uniqueness theorem, gauge class or definition of maximality. We test one precise consequence of their proposal. Does an entire common past determine the relative motion of two bridges if one admits smooth inextendible solutions of their equation with quadratic determinant zeros?

Write $D=\det(g_{\mu\nu})$. We use signature $(+---)$ and equation (3a) of \cite[p.~74]{ER},
\begin{equation}\label{pol}
                  \mathcal P_{\mu\nu}(g)=D^2\Ric_{\mu\nu}(g)=0 .
\end{equation}
The identity $\partial g^{-1}=-g^{-1}(\partial g)g^{-1}$ shows that at most two inverse factors occur after expanding Ricci. Substitute adjugates divided by $D$ and cancel denominators before evaluation. The result is polynomial in the metric and its first two derivatives. Consequently a smooth tensor that is Ricci flat on a dense open set satisfies \eqref{pol} everywhere. This interpretation imposes no independent junction or matter equation.

Here a \emph{wormhole} joins two sheets along a spatially compact throat. The name implies neither traversability nor an event horizon.

A \emph{double} is a connected oriented smooth four-manifold without boundary with a smooth symmetric tensor, two connected open Lorentzian sheets forming its dense regular set and the entire singular set as their common boundary. A \emph{timelike fold} is a smooth singular hypersurface with Lorentzian induced metric and $D=-x^2 a$, $a>0$ smooth, in a defining coordinate $x$. The rank is three and the kernel is transverse. We call a tensor \emph{inextendible} here if every isometric open embedding into a connected smooth four-manifold regular Lorentzian except for timelike folds is onto. An extension need not solve \eqref{pol}, have two sheets or preserve a marking.

\paragraph{What is at stake.}
Restrict Minkowski space to $t<1$ and stretch this interval to the real line while fixing negative times. This gives a trivial failure of uniqueness by omission. Theorem~\ref{motion} keeps both throats for all time and rules out such extensions.

\newpage
\begin{thm}\label{motion}
On the product of the time line with the double of three-space outside two unit balls, there is a continuum $G_d$, $1/16\le d\le1/8$, of solutions of \eqref{pol}.
\begin{enumerate}
\item They coincide for $t<0$, for all sufficiently late times and near both spatial infinities. Each has two timelike folds with round spherical sections of radius one. Their centres attain maximum separation $6+d$ in the displayed flat coordinates.
\item No finite chain of proper pullbacks of absolute degree one through doubles identifies different parameters, even with higher-order intermediate degeneracies.
\item Each $G_d$ is inextendible. For the target it suffices that the singular set be locally a smooth hypersurface with a timelike tangent direction at each point.
\item On the fixed manifold, each diffeomorphism orbit is closed in the relative compact-open $C^\infty$ topology of inextendible doubles with exactly two connected timelike folds and no other singularities.
\end{enumerate}
\end{thm}

No sheets, spatial coordinates or past identifications are fixed in parts 2--4. A proper map has compact inverse images of compact sets. The chains may go in either direction. This choice tests the degree-one gauge proposal discussed in \cite{Marolf,FM}. Part 4 concerns diffeomorphism orbits. It imposes the stated conditions on the limit.

\paragraph{The price of motion.}
The kernel in Theorem~\ref{motion} is radial. Thus the spatial tensor degenerates on the displayed slices. These configurations have flat exteriors, zero asymptotic mass and no identified massive particles. The theorem tests what \eqref{pol} forces by itself. It gives no failure of ordinary vacuum Cauchy uniqueness. A different question, for a temporal kernel and complete positive spatial metrics, is treated in Theorem~\ref{main}.

\section{Two moving spherical joins}
Let $e=(1,0,0)$, $c_1=0$, $c_2=(6+b(t))e$ in Minkowski coordinates $(t,z)$. Assume $|b|\le1/8$ and $|b'|\le1/4$. Put $f_i=|z-c_i(t)|^2-1$. The whole double has the single equation
\begin{equation}\label{doubleeq}
                    q^2=f_1 f_2,\qquad (t,z,q)\in\R^5 .
\end{equation}
The closed tubes $f_i\le0$ are disjoint, so this projects onto the closed exterior. For $q\ne0$ there are two graphs, and at each wall the spatial differential of the vanishing factor is nonzero. Thus \eqref{doubleeq} is a smooth hypersurface. Write $X$ for projection to $(t,z)$ and $G=X^*\eta$, $\eta=\dd t^2-|\dd z|^2$. On either closed sheet $X$ is a homeomorphism onto the closed exterior by the signed square root. In a collar of wall $i$ use
\[
 X(t,u,\omega)=(t,c_i(t)+(1+u^2)\omega),\quad
 q=u\sqrt{(2+u^2)f_{3-i}},\qquad \omega\in S^2 .
\]
In an orthonormal spherical frame the derivative has columns $(1,c_i')$, $(0,2u\omega)$ and the two angular unit vectors multiplied by $r=1+u^2$. Hence
\begin{equation}\label{fold}
 G=\dd t^2-|c_i'\dd t+2u\omega\,\dd u+r\,\dd\omega|^2,
 \qquad D=-4u^2r^4
\end{equation}
per unit angular area (multiply by $\sin^2\theta$ in polar coordinates). At zero the wall contains the timelike direction $\partial_t$ and two spacelike angular directions, with radical of the full tensor $\R\partial_u$. Off the walls $X$ gives flat charts. The reflection $q\mapsto-q$ exchanges the congruent sheets. The sheet and bridge charts overlap with nonsingular transition off the join, as envisaged in \cite[Sec.~2]{ER}. This proves \eqref{pol}. The same local calculation works for finitely many disjoint, smoothly moving subluminal balls, with $r=a_i+u^2$ for radius $a_i>0$.

To identify all manifolds, translate the second ball from $6e$ by $b(t)e$ using a smooth radial cutoff about $6e$ equal to one up to radius $5/4$, zero beyond $3$ and with derivative bounded by $2$ in absolute value. Such a cutoff follows by smoothing a piecewise linear one with slightly wider constant regions. The perturbation of the identity has spatial Lipschitz constant at most $1/4$. The map is bijective by contraction and has invertible derivative. It lifts to the doubles by preserving the sheet sign and using the same $u$ near each wall. This also shows that each sheet is simply connected, since the fixed exterior retracts up to homotopy to three-space with two points removed.

\paragraph{Choosing the common motion.}
Let $p$ be smooth, $0\le p\le1$, supported in $[0,3B]$, with $p(B)=1$ and $|p'|\le1$. For example stretch the compactly supported product $\sigma(s)\sigma(3-s)$ by $s=t/B$ with $B$ larger than the supremum of its derivative in absolute value. Here $\sigma$ is the smooth step in \eqref{clock} below. Set
\begin{equation}\label{pulse}
 a(t)=\frac{\sin(t^2)}{32\sqrt{1+t^2}},\qquad
 b_d(t)=(1-p(t))a(t)+d p(t).
\end{equation}
Then $|a|\le1/32$, $|a'|\le3/32$, so $-1/32\le b_d\le d$, $b_d(B)=d$ and $|b_d'|\le 3/32+1/8+1/32=1/4$. All parameters give the same past and late future. For parts 1--3 one could set $a=0$. The oscillation removes a loss of compactness in part 4.

\begin{lemma}\label{tails}
As $|t|\to\infty$, $b_d(t)\to0$. Every interval of fixed positive length sufficiently far out in either tail contains a point with $|b_d'|\ge1/32$.
\end{lemma}
\begin{proof}
There $b_d=a$. The squared time spans an interval of length greater than $2\pi$, so it attains a multiple of $2\pi$. At such a point $|a'|=2|t|/(32\sqrt{1+t^2})$.
\end{proof}
\paragraph{Can light escape from the moving examples?}
A black-hole region in an asymptotically flat spacetime consists of events that cannot send a causal signal to future null infinity. For the degenerate tensor we can ask a question that needs no convention about causal propagation across a fold. Can light reach the asymptotic end of its own sheet while remaining entirely in the regular set?

\begin{escape}
From every regular event in Theorem~\ref{motion} there is a straight future-directed null ray to the future null infinity of its sheet and a past-directed one to past null infinity. Neither meets a throat.
\end{escape}
\begin{proof}
Write the event as $(t,x,y,z)$, with $x$ along the line of centres. Put $c(t)=6+b_d(t)$. For $s\ge0$ take the ray
\[
 (t+\varepsilon s,\ x+vs,\ y+ws,\ z),\qquad
 \varepsilon=\pm1,\quad |v|=3/5,\quad |w|=4/5 .
\]
It is null since $v^2+w^2=1$. Choose $w$ pointing away from $y=0$, so $|y+ws|=|y|+4s/5$. If $x\le3$, choose $v$ pointing away from $0$. If $x>3$, choose it pointing away from $c(t)$. Either sign works at equality with the chosen centre. Axial distance from that centre cannot decrease, since even the moving centre shifts by at most $s/4$. The ray therefore stays outside its unit ball.

For $0\le s\le2$ the other centre, evaluated at time $t+\varepsilon s$, lies at axial distance at least $5/2$ from the \emph{initial} $x$, since $c\ge6-1/8$. The ray travels at most $6/5$ axially in that interval, leaving a gap greater than one. For $s\ge2$ the transverse coordinate alone has magnitude at least $8/5$. Thus the ray remains in the regular sheet and reaches the corresponding Minkowski null infinity.
\end{proof}

In particular no regular point is hidden from its own future null infinity. This conclusion needs no assertion about light emitted at a degenerate point. We return to the Schwarzschild case in Section~\ref{boundary}.

\section{What a singular pullback can change}
\begin{lemma}\label{proper}
A proper pullback of absolute degree one between doubles induces an isometry of the regular sets. If both determinants have precisely quadratic zeros along smooth joining hypersurfaces, the map is a global diffeomorphism.
\end{lemma}
\begin{proof}
Let $F$ be the map. Every regular source point has invertible differential and regular image by the determinant identity. Since a proper map of nonzero degree is onto and the source regular set is dense, each open target sheet receives regular source points. Connectedness therefore gives a permutation of the two sheets. Each joining point lies in the closure of both, so its image belongs to the join. Thus every regular target point is a regular value. The signs of the Jacobians at its preimages all agree, since they lie on one connected sheet. The absolute degree is one, so there is exactly one preimage. This proves the first assertion.

Use defining coordinates $u,U$ near corresponding joining points and write $U\circ F=uB$ by smooth division. If $D=u^2 a$ and $\widetilde D=U^2\widetilde a$, then
\[
 a=J^2 B^2(\widetilde a\circ F),\qquad J=\det dF .
\]
The equality extends from regular points by continuity. Since $a\ne0$ on the join, $J$ cannot vanish. Now $F$ is a proper local diffeomorphism with constant Jacobian sign on its connected domain. Counting preimages again gives a global diffeomorphism.
\end{proof}

\paragraph{An invariant of the missing tubes.}
By Lemma~\ref{proper} a chain induces an isometry between connected open Minkowski exteriors. Every such isometry is the restriction of an affine Lorentz isometry of all Minkowski space. Indeed preservation of the flat connection gives zero second derivatives in Cartesian coordinates, and connectedness fixes the affine map. The ambient isometry must take the complement $K_d$ of one open exterior onto the other. For events $A=(t,z)$, $A'=(t',z')$ in $K_d$ we have
\begin{equation}\label{diam}
 \max_{A,A'\in K_d}\bigl(|z-z'|^2-(t-t')^2\bigr)=(8+d)^2 .
\end{equation}
All centres at all times lie in a segment of length $6+d$. Adding one radius at each end gives the upper bound. The opposite tips $-e$ and $(7+d)e$ at $t=t'=B$ attain it. The left side is Lorentz invariant. This proves part 2 without choosing a preferred inertial frame or a labelling of the walls.

\section{Why there is no larger extension}\label{maximal}
The projection $X$ in Section~2 is proper. Over a compact set of events, \eqref{doubleeq} bounds $q$, and the double is closed. Thus a sequence with bounded Cartesian projection has a convergent subsequence in the double.

\begin{proof}[Proof of Theorem~\ref{motion}, part 3]
Write $F$ for the isometric open embedding and $U$ for its image. If a regular point lies in $\partial U$, join a nearby point of $U$ to it by an affinely parametrized geodesic in a regular convex normal neighbourhood. The first exit exists since the complement of $U$ is closed. Before that exit the geodesic lifts under $F^{-1}$ to one sheet, where $X$ sends it to an affine line. Its parameter interval is bounded. By properness a sequence approaching the exit has a subsequence converging in the source. Continuity of $F$ and uniqueness of limits put the exit in $U$, a contradiction.

Now suppose $y\in\partial U$ lies on a singular hypersurface. Take a box with wall $x=0$ and $y$ at the origin. One connected regular half meets $U$, hence lies in $U$ by the preceding paragraph. Call it $x>0$. Choose a wall coordinate $s$ with $\partial_s$ timelike at $y$. In a smaller box $\partial_s+v\partial_x$ is timelike for $|v|<m$ for some $m>0$. Keep the other coordinates zero. Choose small $h,d_0>0$ with $d_0<mh$. In $(x,s)$ coordinates the points
\[
             (d_0,-h),\qquad (r,0),\qquad (d_0,h),\qquad 0<r\le d_0,
\]
are joined in order by straight timelike segments in that half. Their slopes have magnitude $(d_0-r)/h<m$.

On this half $X\circ F^{-1}$ is a local Minkowski isometry. Both segments have the same time orientation in its image, since the indicated timelike cone is connected. The images of $(r,0)$ lie in a fixed Minkowski causal diamond, with the endpoints exchanged if necessary. Time is bounded between the endpoint times and each spatial displacement is bounded by the time difference. As $r\downarrow0$, properness again gives a convergent subsequence in the source, forcing $y\in U$. Hence $U$ is closed and open in the connected target. This proof requires no particular order of determinant vanishing in the target.
\end{proof}

\newpage
\section{Which orbit closures can be separated?}\label{closure}
The topology and the class of limits matter. For \emph{any} two tensors on $\R\times S$ agreeing on $t<0$, the time changes
\begin{equation}\label{compression}
                         t\longmapsto kt-e^{-t},\qquad k>0 ,
\end{equation}
are increasing diffeomorphisms and converge smoothly on compact sets to a diffeomorphism onto $(-\infty,0)$. The two pullback families therefore have the same limit. This limit extends to either original tensor. Thus unrestricted orbit-closure identification erases even differences between inextendible examples. Also, with a stationary past, translations can produce a common stationary limit that is itself inextendible. This explains the choice of \eqref{pulse}.

The remaining argument needs smooth control of a varying family of maps near the joins. Here we use quadratic vanishing.

\begin{lemma}[Transport to a timelike fold]\label{transport}
Near a timelike fold there are coordinates $(x,y^1,y^2,y^3)$ in which
\begin{equation}\label{normalform}
       g=h_{ab}(x,y)\,\dd y^a\dd y^b-x^2 N(x,y)^2\,\dd x^2 ,
       \qquad N>0 ,
\end{equation}
with $h$ smooth Lorentzian. A local isometry $X$ of a regular half-collar into Minkowski space has a finite smooth one-sided limit at the fold, locally in $y$.
\end{lemma}
\begin{proof}
Start with a defining coordinate $x$. The tangential block $h$ stays invertible. Transport the wall coordinates along $\partial_x-h^{ab}g_{xb}\partial_a$ to remove mixed terms. The determinant gives the remaining coefficient in \eqref{normalform} by a smooth positive square root. Put $H=xN$, $E_a=\partial_a X$, $n=H^{-1}\partial_x X$. Then $\langle n,n\rangle=-1$, $\langle n,E_a\rangle=0$ and
\begin{equation}\label{frame}
 \begin{aligned}
 \partial_x X&=H n,\\
 \partial_x E_a&=\tfrac12(\partial_x h_{ab})h^{bc} E_c+(\partial_a H)n,\\
 \partial_x n&=h^{ab}(\partial_a H) E_b .
 \end{aligned}
\end{equation}
Indeed $\partial_x E_a=\partial_a(Hn)$ and $\langle\partial_a n,E_b\rangle=-\langle n,\partial_a E_b\rangle$ is symmetric in $a,b$. Differentiate $h_{ab}$ to find the tangential part, and then differentiate the orthogonality relations. The linear system has smooth coefficients right up to zero. Solve from any fixed interior section using smooth dependence on $y$. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{motion}, part 4]
Write $G=G_d$ and suppose $g_j=\varphi_j^*G\to g$ smoothly on compact sets, with $g$ an inextendible double with two timelike folds as in the theorem. Sequences suffice by a countable compact exhaustion. Put $X_j=X\circ\varphi_j$, so $g_j=X_j^*\eta$. We show that a subsequence gives an isometric open embedding of $g$ into $G$.

\paragraph{Both walls persist.}
Choose a loop crossing each $g$-wall transversely once, with the intervening arcs in the two sheets. Such a loop exists by connectedness. It is essential. For example, map the manifold to a circle by sending the sheets outside disjoint collars to the two vertices and the collars across the two different semicircles. The loop winds once. In the $g_j$ geometry an essential loop must meet both walls. Indeed the complement of either one is simply connected. It is covered by the two simply connected sheets each enlarged by a collar of the remaining wall, with connected intersection. Apply van Kampen.

Away from two small crossing segments the determinant stays nonzero along the loop. Along each segment the negative determinant in a fixed chart has strictly positive second derivative near the crossing, also for large $j$. Being nonnegative, it has at most one zero there. Hence there is one crossing on each segment, on distinct walls. Pass to a subsequence so that the wall labels are fixed.

In any small box on a limit wall, $-\det g_j$ has a unique critical graph in the transverse variable, converging smoothly to the zero graph by the implicit function theorem. Here the boxes are shrunk so the second derivative is positive and the first derivative has opposite signs on the two end faces. All zeros lie on this graph. They form a relatively closed subset and also an open one, since the zero set is a smooth hypersurface contained in a graph of the same dimension. On each connected limit wall start with the box containing the crossing. Cover a given compact patch by finitely many connected boxes. Join their centres to the crossing by paths in the wall and cover each path by a finite chain of overlapping boxes. On each overlap a zero in the first box gives a zero in the next for all large $j$, since the critical graphs converge to the wall. The open-and-closed argument then fills the next graph and preserves its label. Finiteness gives one index for the entire compact patch. No uniform collar size on the whole wall is required.

\paragraph{Fixing the frame.}
Straighten these graphs locally and use the coordinates of Lemma~\ref{transport}. The coordinate changes converge smoothly, by smooth dependence of the shift flow. In the new coordinates $N_j\to N$ smoothly as well. Indeed the negative determinant and its first normal derivative vanish at zero, so division by $x^2$ is continuous here by Taylor's integral formula. The normalized normal $n_j=\partial_x X_j/(xN_j)$ extends smoothly across zero because $\partial_x$ spans the kernel there and $X_j$ has rank three with timelike image. Thus \eqref{frame} holds across zero by continuity.

At one base point of the patch corresponding to the stationary tube, subtract the value $a_j$ of the Cartesian time from $X_j$. The spatial value is bounded. On this wall the induced metric $k_j$ is locally the unit cylinder $\dd t^2-\gamma$, so
\[
               \dd t\otimes\dd t=k_j+\Ric(k_j)
\]
in the convention $\Ric(\gamma)=\gamma$. The right side is bounded in the straightened coordinates, since the induced metrics converge with two derivatives and their limit is nondegenerate. Hence the time components of the tangential frame are bounded and their Minkowski norms bound the spatial components too. The unit normal to the stationary cylinder is purely spatial. We obtain a convergent subsequence of the centred position and full frame at the base point.

\paragraph{Propagation.}
System \eqref{frame} gives convergence of the centred position and first derivatives at a fixed nearby regular point. On the connected regular sheet the equations
\[
       \partial_i\partial_k X_j=\Gamma(g_j)^l{}_{ik}\,\partial_l X_j
\]
propagate this convergence in $C^\infty$ on compact sets. More explicitly, integrate the linear position and frame equations along a fixed path and then along coordinate segments with varying endpoints in a box. The coefficients converge with all derivatives, so the solutions do too. A finite cover handles each compact set. Across a fold start on a compact interior section of the half-collar, where all tangential derivatives now converge, and solve \eqref{frame} with parameters through zero. This reaches the second sheet and every wall patch. Returning to the original charts, the centred maps converge locally smoothly to $Y$ with $Y^*\eta=g$. It is a local diffeomorphism on regular sheets and a timelike immersion on the walls.

For the parameter dependence in this argument, consider a compact coordinate box with normal variable $x$ and tangential coordinates $y$. Let $W_j$ collect the centred position, the three tangent vectors and the normalized normal. In these coordinates \eqref{frame} reads $\partial_x W_j=A_j W_j$. The entries of $A_j$ involve $h_j^{-1},\partial_x h_j,H_j,\partial_a H_j$ with $H_j=xN_j$. No division by $x$ occurs in the system. Fix a regular section $x=x_0$ inside the box. If $W$ solves the limiting system with the limiting section data, the equation for the difference is
\[
 \partial_x(W_j-W)=A_j(W_j-W)+(A_j-A)W.
\]
The coefficients are uniformly bounded on the box and the forcing term tends uniformly to zero. The integral equation and Gronwall's inequality give uniform convergence up to and across $x=0$. Differentiating in $y$ gives the same homogeneous system with forcing terms involving previously controlled derivatives. Induction gives convergence of all tangential derivatives, and the equation then gives every normal derivative. This argument also applies along the regular coordinate segments used above.

\newpage
\paragraph{Time cannot escape.}
Suppose along a subsequence $|a_j|\to\infty$. On the moving patch the centred maps then limit to the stationary cylinder $|z-6e|=1$ by Lemma~\ref{tails}. The limiting wall immersion is locally open in this cylinder. Choose a point where $(z-6e)\cdot e\ne0$. Centred time $T$ is a submersion there. Using the inverse function theorem along a transverse curve in the patch, parametrize the maps on one common closed time interval $J$ of positive length as $(T,z_j(T))$, with $z_j\to z$ in $C^1$. Shrink $J$ so the chosen component stays away from zero. Set $w_j=z_j-(6+b_d(a_j+T))e$. Differentiating $|w_j|^2=1$ gives
\[
           b_d'(a_j+T)=\frac{w_j\cdot z_j'}{w_j\cdot e}
                      \longrightarrow 0
\]
uniformly on $J$, since $(z-6e)\cdot z'=0$. This contradicts Lemma~\ref{tails}. The translations are bounded. After passing to a subsequence the original $X_j$ converge smoothly on compact sets to $Z$.

For clarity, the interval $J$ need not be chosen before taking the subsequence. On the chosen interval take $e_0>0$ with $|w_j\cdot e|\ge e_0$ eventually. Then $32|w_j\cdot z_j'|<e_0$ uniformly for large $j$, incompatible with even one point of $J$ at which $32|b_d'(a_j+T)|\ge1$. The threshold in Lemma~\ref{tails} can be chosen after $J$ is fixed.

\paragraph{Lifting the limit.}
The image of $Z$ lies in the closed exterior, and openness puts regular points in its interior. The wall graphs show that each wall maps to its labelled tube boundary. After taking a subsequence each limit sheet has a fixed image sign, determined at one regular base point and propagated along compact paths. The two signs are opposite by a transverse crossing.

Locally on a wall choose target coordinates $(\rho,y)$ with $\rho=|z-c_i(t)|-1$ and $y$ the wall coordinates. Since the wall map has full tangential rank, use $(x,y\circ Z)$ as source coordinates. In these coordinates the Jacobian of $Z$ is $\partial_x(\rho\circ Z)$. Its square has exactly a quadratic zero by $Z^*\eta=g$. Hence $\rho\circ Z=x^2 C$ with smooth $C>0$, by division and nonnegativity. The signed lift $u=\pm x\sqrt C$ is a local diffeomorphism across the join. It agrees with the lifts on the sheets.

Write $L$ for the resulting local isometry into the double. For $p_j\to p$ we have $\varphi_j(p_j)\to L(p)$. Indeed, the projections converge to $Z(p)$. If $p$ is regular, a connected compact neighbourhood of $p$ avoids all the approximating walls for large $j$, so the sign is fixed there. If $p$ is on a wall the product in \eqref{doubleeq} tends to zero regardless of sign. This also gives agreement of independently constructed local lifts on overlaps by uniqueness of limits.

\paragraph{Injectivity at the walls and off them.}
Take a small closed coordinate ball about $p$ on which $L$ is injective. We claim $\varphi_j^{-1}(L(p))$ eventually belongs to its interior. Otherwise, along a subsequence join $\varphi_j(p)$ to $L(p)$ by straight segments in a target chart. Their diameters tend to zero. Each inverse path meets the boundary sphere at some $p_j$. By compactness pass to $p_j\to p_*$ on that sphere. Then $L(p_*)=L(p)$, contradicting injectivity on the ball. Two preimages under $L$ would give disjoint balls both eventually containing the unique $\varphi_j^{-1}(L(p))$. Thus $L$ is an isometric open embedding. Inextendibility of the limit $g$ makes it onto.
This last step uses the direction of the embedding $L\colon(M,g)\to(M,G)$. Inextendibility of $G$ alone would not suffice.
\end{proof}

Closed orbits need not have disjoint invariant neighbourhoods. We claim neither a Hausdorff quotient nor separation under chains that alternate arbitrary orbit limits with singular maps. The common tails have bounded speed but unbounded acceleration. The result uses smooth local convergence, with no uniform bounds at temporal infinity.

\newpage
\section{A separate result with positive spatial metric}\label{temporal}
On a timelike fold the quotient by the radical is Lorentzian. A three-plane either contains the radical or maps onto this quotient, so no spatial slicing there has negative definite restriction. We now change the type of join. The result is weaker because it distinguishes extendible geometries.
\begin{thm}\label{main}
For every $d>0$ there is a smooth solution $g_d$ of \eqref{pol} on $\R_t\times\R_u\times S^2$ with the following properties.
\begin{enumerate}
\item All solutions agree on $t<0$. Each open sheet is an entire Schwarzschild exterior of mass $1/2$. Reflection in $u$ exchanges them.
\item The spatial metric $-g_d|_{\dd t=0}$ is positive definite and complete. At the bridge $u=0$ the kernel is $\R\partial_t$, the tensor has rank three and $D$ has transverse order exactly two at every point.
\item Distinct parameters give inequivalent solutions, even under the chains above.
\item Each solution embeds isometrically as a strictly smaller open subset of the original bridge. The closure of the original diffeomorphism orbit in the compact-open $C^\infty$ topology contains the whole family.
\end{enumerate}
\end{thm}

The fourth assertion explains the scope of the counterexample. Nothing has been cut out of either open exterior. What is missing consists entirely of points of the degenerate hypersurface. The examples distinguish smooth extensions of the regular field. We obtain no maximal uniqueness result in this temporal-kernel class.

\paragraph{A clock with two different ranges.}
Use the Schwarzschild radius as unit of length, set $r=1+u^2$ and let $\gamma$ denote the unit round metric. Einstein and Rosen's bridge then reads
\begin{equation}\label{orig}
 g_*=\frac{u^2}{r}\,\dd T^2-4r\,\dd u^2-r^2\gamma .
\end{equation}
Write $\sigma(t)=b(t)/(b(t)+b(1-t))$, where $b(t)=e^{-1/t}$ for $t>0$ and $b(t)=0$ otherwise. This smooth nondecreasing step is zero for $t\le0$ and one for $t\ge1$. Define
\begin{align}
 C_d(t)&=\tanh t+d\sigma(t), & I_d&=(-1,1+d),\label{clock}\\
 T_d(t,u)&= C_d(t)+\tfrac18\log\frac{1+u^2e^t}{1+u^2e^{-t}} .\label{time}
\end{align}
The positive derivative of $C_d$ and its two limits give $C_d(\R)=I_d$. At $u=0$ the logarithm vanishes. For each fixed $u\ne0$ the logarithmic term tends to opposite infinities at the two ends of time.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.83cm,y=0.52cm,>=stealth]
\definecolor{sea}{HTML}{006C70}
\definecolor{deep}{HTML}{153755}
\foreach \i/\d in {0/1,7/2}{
\begin{scope}[xshift=\i cm]
\fill[blue!4] (-2.65,-2.4) rectangle (2.65,4.6);
\draw[->,gray] (-2.8,0)--(2.9,0) node[right] {$u$};
\draw[gray!50,dashed] (-2.65,-1)--(2.65,-1) (-2.65,1+\d)--(2.65,1+\d);
\draw[very thick,red!55!black,densely dotted] (0,4.6)--(0,1+\d) (0,-1)--(0,-2.4);
\draw[line width=1.8pt,sea] (0,-1)--(0,1+\d);
\draw[sea,fill=white,thick] (0,-1) circle (2.2pt) (0,1+\d) circle (2.2pt);
\draw[<->,deep] (0.55,-1)--(0.55,1+\d) node[midway,right] {$\the\numexpr\d+2\relax$};
\node[left] at (-.16,1+\d) {$\the\numexpr\d+1\relax$};
\node[left] at (-.16,-1) {$-1$};
\node[above] at (0,4.7) {$d=\d$};
\draw[->] (-2.65,-2.4)--(-2.65,4.9) node[above] {$T$};
\end{scope}}
\end{tikzpicture}
\caption{Images in the original bridge. Every point off the axis is included. On the axis the solid interval is included and the dotted rays and endpoints are omitted. The vertical scale is Schwarzschild time, not proper time on the kernel.}
\end{figure}

For estimates put $P=\partial_t T_d$, $Q=\partial_u T_d$ and $m_\pm=u^2e^{\pm t}/(1+u^2e^{\pm t})$. Then
\begin{equation}\label{bounds}
 P=C'_d+\tfrac18(m_++m_-)>0,\qquad
 uQ=\tfrac14(m_+-m_-),\qquad |uQ|\le\tfrac14 .
\end{equation}
In particular $F_d(t,u,\omega)=(T_d(t,u),u,\omega)$ is an injective local diffeomorphism everywhere, with image
\[
 \{u\ne0\}\ \cup\ \{u=0,\ T\in I_d\}.
\]
This open embedding is not proper. For instance $t\to+\infty$ at the bridge approaches the omitted upper endpoint.

\begin{proof}[Verification of the field and the spatial geometry]
Let $g_d=F_d^*g_*$. Substitution of $\dd r=2u\,\dd u$ in the Schwarzschild exterior gives \eqref{orig} off the join. Section~\ref{lean} also checks the curvature directly. The polynomial equation follows by continuity. Evenness in $u$ and the common past follow from \eqref{time}. In angular frames of unit area relative to $\gamma$,
\begin{equation}\label{det}
 D_d=-4u^2r^4P^2,\qquad g_d\big|_{u=0}=-4\,\dd u^2-\gamma .
\end{equation}
The second expression is the full tensor evaluated there. The coefficient of $u^2$ in the determinant is $-4C_d'(t)^2<0$. On time slices the spatial radial coefficient is
\[
 4r-\frac{(uQ)^2}{r}\ \ge\ 4r-\frac{1}{16r}\ \ge\ 3r .
\]
The spatial metric dominates the complete product $\dd u^2+\gamma$. Its Cauchy sequences converge in the product and hence in the spatial metric, since both metrics induce the manifold topology.
\end{proof}

\paragraph{Fixing the clock at infinity.}
At both spatial ends the limiting time is $A_d(t)=C_d(t)+t/4$. Indeed with $v=1/u$ the logarithm in \eqref{time} becomes $\log(v^2+e^t)-\log(v^2+e^{-t})$, smooth even at $v=0$. The function $A_d$ is a diffeomorphism of $\R$ and is independent of $d$ on $t<0$, which it maps onto itself. Using $A_d(t)$ as the new time coordinate preserves agreement throughout the past and fixes the limiting Schwarzschild time at both ends. This normalization does not fill the omitted rays.

\paragraph{A density on a temporal kernel.}
Consider a direct map between such quadratic doubles with kernel tangent to the join, without assuming it preserves angles. On a generator of the join, the kernel forces the time component to be a function $f(t)$ with $f'\ne0$. In frames of unit angular area, write the metric there as $-h\,\dd u^2-\gamma_0$, with $\gamma_0$ the positive metric on the angular quotient. Write $D=-u^2w^2$ where $w>0$. The quotient by the kernel is Euclidean after changing sign. The tangent plane of the join in this quotient and its orthogonal line must be preserved. Hence on the join
\begin{equation}\label{normal}
 h=B^2\widetilde h,\qquad J^2=B^2 f'^2,\qquad
 w^2=J^2 B^2\widetilde w^2 .
\end{equation}
Target quantities are evaluated at the image. Time shear is allowed. Dividing these relations shows that $(w/h)|\dd t|$ is intrinsic. In \eqref{det} it is $\tfrac12 C'_d|\dd t|$. A proper restriction to the generator is onto because its image is open and closed in the target line. Its total density is therefore $(2+d)/2$, proving separation under direct maps. This invariant measures the rate of degeneracy transversely. The kernel curve itself has zero metric length.

\section{Chains through more degenerate metrics}\label{chains}
Call a sequence confined if it lies in a compact subset of the whole double. A continuous proper map preserves and reflects confinement, by taking compact images and compact inverse images. By Lemma~\ref{proper}, even when an intermediate determinant vanishes to higher order, a chain induces an isometry of the open sheets preserving confinement in both directions. The isometry need not extend through any intermediate join.

On a Schwarzschild sheet call $q$ accessible if a confined sequence has $r\to1$ and $T\to q$. The accessible set is exactly $I_d$. Indeed a confined sequence has a subsequence converging to a point with $u=0$, giving $q=C_d(t)$ there. Conversely hold $t$ and the angles fixed with $C_d(t)=q$ and take $u\to0$ on the chosen side.

Any exterior isometry preserves $r$, since the square of the curvature tensor is $12/r^6$ by \eqref{curv} below. On each cylinder $r>1$ constant, the kernel of the cylinder's intrinsic Ricci tensor is precisely the time line. Its fixed normalization gives $\partial_T\mapsto\pm\partial_T$ with constant sign on a connected sheet. Taking metric duals gives $\dd T_{\rm target}=\pm\dd T_{\rm source}$ under pullback, hence $T_{\rm target}=\pm T_{\rm source}+c$. The accessible interval thus has invariant width $2+d$. This proves the third part of Theorem~\ref{main} for arbitrary allowed chains.

\section{Why the clock examples extend}\label{boundary}
For a general smooth time change $T(t,u)$ in \eqref{orig}, with $T_t>0$ away from the bridge, one has $D=-4u^2r^4T_t^2$. Precisely quadratic vanishing forces $T_t(t,0)>0$ by continuity. If each open sheet is covered and $T(\R,0)=\R$, the map is a bijective local diffeomorphism and thus a diffeomorphism. In particular this occurs if $T=t$ outside a bounded time window. This clock gives up agreement in the late future. It keeps the entire common past and both full exteriors.

In the Schwarzschild family the image in \eqref{orig} omits the two closed rays on the join. Replace $T_d$ by
\[
                         T_{d,k}(t,u)=T_d(t,u)+kt,\qquad k>0 .
\]
Its time derivative is $P+k>0$ and its range is all of $\R$ for every $u$, including zero. It gives a global diffeomorphism. Joint smoothness in $(k,t,u)$ at $k=0$ proves convergence of the pullbacks with all derivatives uniformly on compact subsets. This proves the final assertion of Theorem~\ref{main}.

Consequently any continuous diffeomorphism-invariant map into a Hausdorff space defined on the corresponding orbit closure has a single value on that family. The accessible width is discontinuous there. A convention identifying all such limits or identifying nonproper open embeddings removes the distinction. The solutions admit larger extensions. No claim of distinct maximal developments is implied.

\paragraph{What changes at the Schwarzschild radius?}
In Theorem~\ref{main} the two regular sheets are always the same Schwarzschild exteriors. The interval $I_d$ records which limiting Schwarzschild times are accessible on the degenerate join. In the Kruskal extension \cite{Kr} the metric is nondegenerate at the horizon. In fact, in the right exterior with $2M=1$, the null coordinates
\[
 U=-\sqrt{r-1}\,e^{(r-T)/2},\qquad V=\sqrt{r-1}\,e^{(r+T)/2}
\]
both tend to zero as $r\downarrow1$ at any finite limiting $T$. At a fixed angle these limits give a single point on the bifurcation sphere. Thus the width of $I_d$ measures neither a horizon lifetime nor a freedom to choose different black-hole interiors. The uniqueness theorem for maximal globally hyperbolic vacuum developments \cite{CBG} assumes a Lorentzian spacetime, whereas our tensors lose rank at the joins.

\section{Relation to previous work}
Klinkhamer constructed several static vacuum defects in flat space by removing disjoint balls \cite{K}. Feng \cite[Eq.~(4)]{Feng} pointed out that accepting a time-dependent example as everywhere flat would leave the radius unconstrained. He argued for a thin-shell interpretation.

Dimaschko's topological dressing method \cite[Eqs.~(5)--(9), (13)--(15)]{Dress} goes beyond a free spherical radius. It takes two copies of the complement of a compact region $\Omega$ and joins them along its boundary. He proposes a further variational condition on $\Omega$ to select that boundary. His analysis of radial motion \cite[Sec.~3]{D1} allows arbitrary $b(t)$ in the regularized equations. In \cite[p.~2]{Osc} he explicitly distinguishes the local vacuum equations from the additional principle used to determine the radius. See also \cite{D2}.

In Theorem~\ref{motion} the two radii are fixed. Only the relative motion changes, with identical metric data before and after the change. Equation~\eqref{diam} detects it independently of the inertial frame. We impose no variational rule on the tubes.

Horowitz used degenerate pullbacks in first-order gravity \cite{H}. Marolf studied degree-one invariance \cite{Marolf}. Fu and Marolf discuss interpreting such maps as gauge \cite[Sec.~3.3]{FM}. Lemma~\ref{proper} treats a specific proper-map class. Briscese and Calogero considered time substitutions losing invertibility on time slices \cite{BC}. In \eqref{time} the differential is everywhere invertible and the global map fails to be proper.

Degenerate phase boundaries \cite{BJ}, open regions of degeneracy \cite{Sen}, other defect solutions \cite{W}, passage through a bridge \cite{Kat}, lightlike shells \cite{GNPS}, distributional thin shells \cite{BGV} and signature change \cite{AL} involve different hypotheses. The determinant here has the same sign on both sides. Our pointwise calculation of \eqref{pol} supplies no distributional junction law. Every past slice meets the singular set.

\section{Direct verification and the Lean formalization}\label{lean}
For the Schwarzschild example the following calculation supplies an independent check of the vacuum equation without invoking a classification of spherically symmetric solutions. Write $a=u/\sqrt r$, $b=2\sqrt r$, $c=1/(2r^2)$ and $L=1/r^3$. In a regular spherical chart take
\[
 e^0=a\,\dd T,\qquad e^1=b\,\dd u,\qquad
 e^2=r\,\dd\theta,\qquad e^3=r\sin\theta\,\dd\phi.
\]
With the Lorentz metric $\operatorname{diag}(1,-1,-1,-1)$ the independent nonzero connection forms are
\[
 \omega^0{}_1=c\,\dd T,\quad
 \omega^2{}_1=a\,\dd\theta,\quad
 \omega^3{}_1=a\sin\theta\,\dd\phi,\quad
 \omega^3{}_2=\cos\theta\,\dd\phi .
\]
The remaining entries follow by skew symmetry after lowering the first index. Direct differentiation gives $\dd e^i+\omega^i{}_j\wedge e^j=0$ and
\begin{equation}\label{curv}
 \Omega^i{}_j=\dd\omega^i{}_j+\omega^i{}_k\wedge\omega^k{}_j
     =\lambda_{ij}\,e^i\wedge e^j\quad (i<j),\qquad
 \lambda_{01}=\lambda_{23}=L ,
\end{equation}
with the four other $\lambda_{ij}=-L/2$. For example $a'=1/(r\sqrt r)$, $c'=-2u/r^3$, and the coefficient of $\dd\theta\wedge\dd\phi$ in $\Omega^2{}_3$ is $(1-a^2)\sin\theta$. All forms used in these identities extend smoothly through $u=0$.

Let $E$ be the matrix of the $e^i$, $\Delta=\det E$ and $V_i$ the columns of its adjugate. The contraction
\begin{equation}\label{adj}
       \Delta^3\sum_{i,j}\Omega^i{}_j(V_i,Y)e^j(X)
\end{equation}
vanishes for every $X,Y$ by \eqref{curv}, since $e^j(V_i)=\Delta\delta^j_i$ and $L-L/2-L/2=0$. Off the bridge it is exactly $\Delta^4\Ric(X,Y)$ and $D=-\Delta^2$. The polynomial \eqref{pol} and \eqref{adj} are continuous and agree there, hence everywhere. At $u=0$ the forms cease to be a basis and no inverse is taken.

\paragraph{What Lean checks.}
The companion ZIP (\doi{10.5281/zenodo.25758279}) is also embedded in this PDF. Run \code{sh verify.sh} with Lean~4.28.0 and Mathlib v4.28.0. The seven new modules also run with \code{sh verify.sh --new} using Lean alone. Their results include the following statements.

\emph{Light rays.} In \code{Rays.lean}, \code{ER.escapeBoth} gives one spatial direction for both time signs, proves the null identity, excludes both closed tubes for all forward parameters and proves escape beyond every transverse bound. It uses increments $(\pm5s,\pm3s,\pm4s,0)$, a rescaling of Section~2. Its hypotheses on $b$ are $32b\ge-1$ and the secant identity $b(u)-b(t)=(u-t)a$ for some $|4a|\le1$. These follow from \code{ER.travelControl} and the mean value theorem. The identification of the escaping rays with points of null infinity uses the flat sheets.

\emph{Extensions.} In the namespace \code{ER.Global}, \code{maximalFromCones} proves surjectivity from local data. It uses compactness of Cartesian boxes, the two continuous branches over the closed exterior, regular geodesic boxes, straight development of lifted geodesics, timelike strips and preservation or reversal of time orientation on each half. Lean proves the first-exit contradiction, fills the connected half and bounds the sequence in the diamond.

\emph{Orbits.} The file \code{Folds.lean} checks the frame algebra from first derivatives, uniqueness of a zero under strict convexity and the lift slope. The lemmas \code{crossingLabels} and \code{finitePatch} handle the crossings and finite chains. The theorem \code{relativeOrbitClosed} assumes a countable local base, local topological and isometry data, inextendibility of admissible limits and \code{FrameData}. The last input includes the moving-cylinder estimates for escaping translations, velocity peaks, and subsequential convergence to local isometries for bounded translations. Lean excludes escape, glues the local limits, proves injectivity by the compact sphere argument and deduces relative closedness.

\emph{Scope.} These are conditional geometric reductions. The construction of the chart data from arbitrary smooth metrics, the transport and compactness argument for the frames, and smooth division at the walls remain written proofs. The accompanying Mathlib module checks \code{ER.twoBridgeFamily}, the determinant, kernel, moving coframe, diameter and oscillation estimates. It also checks the Schwarzschild and toroidal calculations, pullback tests, the Misner series and its cylinder equation. Atlas and degree arguments, classification of regular isometries, geometric interpretation of the curvature calculation, global gluing and vacuum development are outside this formalization. See \code{README.md} for the proof map.

\appendix
\section{Two toroidal joins with temporal kernel}
\begin{thm}\label{flat}
On $\R\times S^1\times\mathbb T^2$ there is a continuum of inequivalent vacuum doubles with two toroidal bridges. They agree for $t<0$, have complete spatial slices and temporal kernels, and their determinants have precisely quadratic zeros. Every regular sheet is flat and has the same image in a flat spacetime.
\end{thm}
\begin{proof}
Write $x$ modulo $2\pi$ and $y,z$ for flat torus coordinates. Set $s=\sin x$. Pull back $\dd\tau^2-\dd x^2-\dd y^2-\dd z^2$ by
\begin{equation}\label{graph}
                 \tau=s\tanh T_d(t,s)
\end{equation}
with spatial coordinates unchanged. Put $w=\tanh T_d(t,s)$, $\mu=1-w^2$. The two relevant derivatives are
\[
 \alpha=\tau_t=s\mu P,\qquad \beta=\tau_x=(w+s\mu Q)\cos x .
\]
Equation~\eqref{bounds} gives $|\beta|\le |w|+(1-w^2)/4<1$. Hence the spatial metric is positive definite, and it is complete by compactness. The determinant $-\alpha^2$ vanishes exactly at $x=0,\pi$, quadratically because $\cos x=\pm1$ there. At each join the full tensor is
\[
 -(1-\tanh^2 C_d(t))\,\dd x^2-\dd y^2-\dd z^2 .
\]
The transformation $x\mapsto-x$ reverses $\tau$ and exchanges the sheets. The open sheet $0<x<\pi$ maps diffeomorphically to
\[
                |\tau|<\sin x,\qquad 0<x<\pi ,
\]
times the flat torus. The negative sheet is its reflection. This proves the vacuum identity and gives the common past. For the direct density test \eqref{normal}, the normal coefficient is $h=1-\tanh^2 C_d$ and the positive determinant factor is $h C'_d$ in signed distance coordinates at either join. The resulting density has total $2+d$. Permuting joins cannot affect this number.

For the stronger chain test, lift a regular-sheet isometry to the universal covering domain in Minkowski space. The lift is affine because it preserves the flat connection. The lattice of deck translations spans the $y,z$ plane and is carried to itself, so the orthogonal $(\tau,x)$ plane is preserved by the linear part. The induced affine map of the planar domain permutes the two corners $(0,0)$ and $(0,\pi)$, its only nonsmooth boundary points. Their separation forces the spatial unit direction to map to itself up to sign and the time direction likewise. Thus $x$ goes to $x$ or $\pi-x$ and $\tau$ goes to $\pm\tau$. For a sequence approaching either corner, the accessible limits of
$\operatorname{artanh}(\tau/\sin x)=T_d(t,s)$ form $I_d$ by the same compactness argument as before. Its width is invariant, even under chains.
\end{proof}

\section{Transfer to several spherical bridges}\label{multi}
\begin{prop}\label{transfer}
Let $(S,h_0)$ be a smooth Riemannian double of a connected manifold across finitely many compact nonempty boundary components. Let $\iota$ denote its isometric reflection. Assume that a smooth vacuum metric $\dd\tau^2-h_\tau$ exists near $\{0\}\times S$ with $h_{-\tau}=h_\tau$ and $\iota^*h_\tau=h_\tau$. Then there are pairwise nonisometric smooth vacuum doubles with those joining components, identical pasts, positive spatial metrics, temporal kernels and quadratic determinant zeros. They remain distinct under chains through quadratic doubles.
\end{prop}
\begin{proof}
Choose an odd defining function $s$ positive on the first sheet, with unit normal derivative at the joins. Require the development to be defined for $|\tau|\le |s|$ and
\begin{equation}\label{input}
                   h_\tau(v,v)\ge(\dd s(v))^2\qquad(|\tau|\le |s|).
\end{equation}
Use \eqref{graph} with this $s$. Since $|\partial_s\tau|\le |w|+(1-w^2)/4<1$, the induced spatial metric is positive definite by \eqref{input}. The Jacobian has determinant $s\mu P$, so the determinant of the pullback is $-s^2\mu^2P^2\det h_\tau$. The regular sheets cover $|\tau|<|s|$ on the respective halves, with reflection paired with time reversal. Continuity gives the vacuum identity. At a join use initial unit angular area and the normal $s$. The normal coefficient is $h=1-\tanh^2 C_d$ and the determinant factor is $hC'_d$. Every generator has the same total density $2+d$. Lemma~\ref{proper} and \eqref{normal} give the assertion even if the joins are permuted.

For existence of $s$, use disjoint collars with signed $h_0$-distance $\xi$. Compactness and evenness give $h_\tau\ge(1-C\tau^2)h_0$ there for small $|\tau|$. Choose smooth odd $\beta$ equal to $\xi$ near zero, increasing up to constants on either side with $|\beta'|\le1$. Set $s=\delta\tanh(\beta/\delta)$ for small $\delta>0$ with $C\delta^2\le1$. Then
\[
 |\dd s|_{h_0}^2\le(1-s^2/\delta^2)^2\le1-Cs^2 ,
\]
proving \eqref{input}. Outside the collars on one side take a positive function $v$ with value and first derivative smaller than any prescribed positive continuous tolerance. Indeed a locally finite smooth partition of unity $\chi_i$ with compact supports gives $v=\sum_{i\ge1}c_i\chi_i$ by making each positive $c_i$ small enough that the summand and its first derivative are bounded by $2^{-i}$ times the tolerance. Ensure $h_\tau\ge h_0/2$ for $|\tau|\le v$ and $|\dd v|_{h_0}<1/2$. Interpolate with the collar constants using fixed cutoffs on compact bands. Choose both $\delta$ (so the collar constants have magnitude below $\delta$) and $v,|\dd v|_{h_0}$ small relative to the fixed cutoff derivatives on these bands. This preserves the strict bound. Reflect oddly. No uniform existence time on noncompact ends is required.
\end{proof}

\begin{cor}\label{misner}
There are examples in Proposition~\ref{transfer} with two spherical bridges and two asymptotically flat spatial ends on the initial vacuum slice.
\end{cor}
\begin{proof}
Use the time-symmetric two-hole Misner data \cite{M,Leski}. For clarity, the equal-hole version has the metric
\[
 h_0=\Phi^4(\dd y^2+\gamma),\qquad
 \Phi=\sum_{j\in\mathbb Z}
       \big(\cosh(y+2j\ell)-\cos\theta\big)^{-1/2},\quad\ell>0 ,
\]
with $y$ of period $4\ell$ and the two poles $(y,\theta)=(0,0),(2\ell,0)$ removed. Reflection $y\mapsto2\ell-y$ fixes the spheres $y=\ell,3\ell$ and interchanges the punctures. With $z=\cos\theta$ the cylinder Laplacian on these functions is $\partial_y^2+(1-z^2)\partial_z^2-2z\partial_z$. Direct differentiation gives $\Delta_{\rm cyl}\Phi_j=\Phi_j/4$ off the pole. To justify summation, write $s=y+2j\ell$. Each tail term equals
\[
 \sqrt2\,e^{-|s|/2}(1-2ze^{-|s|}+e^{-2|s|})^{-1/2}.
\]
On compact coordinate sets, for $|j|$ large the parenthesis stays above $1/2$. Every fixed derivative is thus $O(e^{-|j|\ell})$, including in smooth angular charts at the axis. It follows that $R(h_0)=\Phi^{-5}(2\Phi-8\Delta_{\rm cyl}\Phi)=0$ by the conformal scalar curvature formula. At a pole the singular term has leading part $\sqrt2/\text{distance}$, yielding an asymptotically flat end by inversion. With zero second fundamental form the vacuum constraints hold. Local vacuum development and geometric uniqueness \cite{Rendall} give the two symmetries in Gaussian normal coordinates, after restricting to a symmetric neighbourhood if necessary. Proposition~\ref{transfer} applies.
\end{proof}

The corollary supplies two spherical joins in a dynamical vacuum construction. We use the quadratic class for its chain statement. The stronger argument in Section~\ref{chains} also needs information about the regular isometries, which we have supplied for the Schwarzschild and toroidal examples. No equilibrium of separate static masses is assumed.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}